\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Length transfers and tangent directions]{Length transfers and tangent directions at a spatial convex hull volume maximum}
\begin{abstract}
We derive two necessary conditions for the maximization
of spatial convex hull volume at unit length. At a finite
optimum an affine strain strengthens the second variation
for a transfer between two edge lengths. In every boundary
triangulation, deleting any two nonparallel tree edges
leaves three components represented together on a triangle.
For the limiting problem the total length in any one
unoriented tangent direction is at most $1-\sqrt3/2$.
The results apply to paths and to connected sets, with
the appropriate finite approximations.
\end{abstract}
\maketitle

\section{Two problems}
Write $W=6\vol_3(\conv E)$. With length at most one let
$M$ denote the supremum of $W$, taken either over rectifiable
paths with traversal length, or over compact connected sets
with Hausdorff length. We keep the two choices separate.
These are spatial problems in \cite[II.4]{K}. In each case
the one-turn helix gives $M\ge1/(3\sqrt3\pi)$, by \cite{V}.
Neither sharp constant is determined here.

Take the finite problem with at most $n$ vertices, a
polygonal path or a straight-edge tree respectively, with
total edge length at most one. Write $m$ for its maximum
of $W$, and take $n\ge4$. A maximum exists after anchoring
one vertex by compactness over finitely many abstract
graphs. It has positive volume and total length one.
Contract zero edges. For each remaining edge $i$ write
$l_i$ for its length, $u_i$ for its unit direction in
any fixed orientation, and $P_i=u_i u_i^t$.

Triangulate the hull boundary using only extreme points,
choosing one vertex label at each. Write $F$ for the
outward oriented sum of the determinants of the triangle
vertices. It is translation invariant by edge cancellation.
At the optimum $F=m$ and nearby it is a lower bound on
$W$. Indeed cone to a fixed interior point. Small motions
give a piecewise affine displacement of Lipschitz constant
less than one on the finite triangulation, hence an
injective orientation preserving deformation into the new
hull, as in \cite{Leaves}. In particular we may work with
any fixed triangulation even at a nonsimplicial polytope.

\begin{theorem}\label{strain}
View $F$ as a function of the lengths with directions
fixed. Write $H$ for its Hessian. For $\sum_i b_i=0$,
\[
    -b^t H b\ \ge\ \frac{9m}{2}
                    \left\|\sum_i b_i P_i\right\|_F^2 ,
\]
where the norm is Frobenius. In particular
\[
     H_{ij}\ge\frac{9m}{2}\big(1-(u_i\cdot u_j)^2\big)
                              \qquad(i\ne j).
\]
Deleting any two nonparallel edges leaves three components
such that a triangle of the chosen boundary triangulation
has one label in each.
\end{theorem}

\begin{theorem}\label{direction}
Let $\mu$ be the probability law of the unit tangent under
length measure, taking directions modulo sign. For a finite
optimum set $\mu=\sum_i l_i\delta_{[u_i]}$ and $B=m$.
For an arbitrary maximizing path or maximizing embedded
finite tree of rectifiable arcs set $B=M$ in its own
problem. For every unit vector $z$,
\[
 3B\max_{[u]\in\operatorname{supp}\mu}|u\cdot z|
 \le\frac12\iint |\det(z,u,v)|d\mu(u)d\mu(v)
 \le\frac1\pi\left(\int |z\times u|d\mu(u)\right)^2 .
\]
Consequently each atom has mass at most $1-9\pi B/2$,
in particular at most $1-\sqrt3/2$ for the limiting
problems.
\end{theorem}
The finite tree of arcs in the connected problem can
be chosen with at most four leaves by \cite{Leaves}.
The mass restriction counts all disjoint intervals of
parallel motion together, including opposite traversals.

\section{The strain calculation}
Use independent edge vectors as variables, with one
vertex fixed. Changing a single edge translates one
component, hence $F$ is affine in that vector, since
two occurrences of the translation vector in a
determinant vanish. Thus $H_{ii}=0$. For total length
$L$ we have $F\le mL^3$ locally with equality at the
optimum. Differentiation gives the vector gradients
$3m u_i$. Applying a common linear map $I+\epsilon A$
to the configuration and differentiating the determinant
and length gives
\[
              \sum_i l_i P_i=I/3 .
\]
This isotropy identity holds likewise for the limiting
maximizers by applying the linear map directly, using
the arclength formula on each arc or along the traversal.

Set $S=\sum b_i P_i$, and let $A$ be any symmetric
trace-free matrix. Consider first-order variations of the
vectors $l_i u_i$ given by $X_i=b_i u_i$ and
$Y_i=l_i A u_i$. Both have zero first length variation.
Write $Q$ for the positive semidefinite second differential
of $mL^3-F$. We have
\begin{align*}
 Q(X,X)&=-b^t H b,\\
 Q(Y,Y)&=m\left(2\operatorname{tr}A^2
                  -3\sum_i l_i(u_i^t A u_i)^2\right),\\
 Q(X,Y)&=3m\operatorname{tr}(AS).
\end{align*}
Indeed the second length derivative along $Y$ sums
$l_i(|A u_i|^2-(u_i^t A u_i)^2)$, and the second
derivative of the determinant factor is
$-\operatorname{tr} A^2$. The mixed length derivative
vanishes as $X$ is radial on each edge. For the mixed
derivative of $F$, apply $I+tA$ after the length
variation $sX$. The mixed coefficient vanishes by
$\operatorname{tr} A=0$, and includes the gradient
paired with $(b_i A u_i)_i$. Moving this term to the
other side gives the stated sign.

Take $A=S$ and use $Q(X-3Y/2,X-3Y/2)\ge0$, dropping
the nonpositive term from the sum of squares. This gives
the first inequality. For $b_i=1,b_j=-1$ and all other
entries zero use
$\|P_i-P_j\|_F^2=2(1-(u_i\cdot u_j)^2)$ and the zero
diagonal to obtain the second.

\section{Three components on a triangle}
Label the components $A,B,C$ after cutting $i,j$, with
$C$ in the middle. Orient the cut edges towards $A,B$
respectively, so increasing their lengths translates
these components along $u_i,u_j$. For a vertex at $p$
write $z_p=\det(u_i,u_j,p)$. Then
\[
 H_{ij}=\sum_{(a,b,c)}
        \epsilon_{abc}(z_a+z_b+z_c),
\]
where only triangles with $a\in A,b\in B,c\in C$ are
used and $\epsilon_{abc}$ is the sign of that order
relative to the outward orientation.

To verify the formula add a boundary sum to the mixed
coefficient on each triangle. For a directed side $ab$
from $A$ to $B$ add $z_a+z_b$, reversing the sign
for the reverse direction and adding zero on all other
sides. These changes sum to zero. A triangle ordered
$A,A,B$ has mixed coefficient $z_1-z_2$, and one ordered
$A,B,B$ has $z_3-z_2$. Both cancel with the addition.
A triangle ordered $A,B,C$ contributes $z_3$ before
the addition, giving the formula by alternation.
The strict lower bound for nonparallel directions proves
Theorem~\ref{strain}.

For example if the cut edges terminate at leaves, only
the two triangles on the edge between the leaves can
contribute. For nonparallel directions that edge must
exist. If $p,q$ are the opposite vertices, then
\[
 \left|\frac{u_i\times u_j}{|u_i\times u_j|}\cdot(p-q)\right|
       \ge \frac{9m}{2}|u_i\times u_j|.
\]
For two leaves at a common balanced trivalent junction
the right side is $9\sqrt3 m/4$. Leaf adjacency in
\cite{Leaves} used a secondary maximization. The present
estimate for nonparallel pairs needs no secondary choice.

\section{Stretching across a cut}
Take first a finite optimum. For a fixed unit vector
$z$, translate one component across edge $i$ by $t z$.
As a function of $t$, $W$ is convex. Indeed in projection
perpendicular to $z$ each fibre has upper endpoint the
maximum of affine functions of $t$ over fixed barycentric
representations, and lower endpoint the minimum.
Integration proves convexity. The local supporting
polynomial and its derivative therefore give globally
\[
                    W(t)\ge m+3m t\, u_i\cdot z
\]
when the translated side is the head side.
On the other hand for a polygonal tree with edge vectors
$v_i$ one has
\[
                     W\le\sum_{i<j<k}|\det(v_i,v_j,v_k)|.
\]
For clarity, grow it from one root. Adding an edge $v$
increases volume by at most $|v|/3$ times the old hull's
projection area normal to $v$, by summing pyramids on
visible facets. Their heights are bounded by the positive
normal components of $v$ since the edge starts inside.
In the planar projection the same argument bounds the
area by half the sum of absolute pair determinants,
using the projected width bound by total variation.
Lower-dimensional hulls follow directly by the pyramid
formula or the segment case. These arguments also allow
intersecting tree images by using the abstract edges.

Replace $v_i$ by $v_i+t z$, divide by $t>0$ and let
$t\to\infty$. The surviving terms are at most the sum
over all pairs of $l_j l_k|\det(z,u_j,u_k)|$. Reversing
$z$ gives the absolute value on the left.

For the limiting assertion split a maximizing arc at
a parameter with unit tangent $u$ in the sense of
one-sided differentiability on both sides. Translate
the forward component by $t z$ and use the hull of
the two parts, keeping both copies of the cut point.
The volume is again convex in $t$ by the fibre argument,
now using finite convex combinations of points of the
two compact parts. We justify its lower slope without
assuming smoothness of hull volume.

Write $G(v)$ for six times the hull volume after a
translation by $v$. Joining the cut ends gives
$G(v)\le M(1+|v|)^3$. Translate by $-tu$,
remove the first $t$ of the forward arc after the cut,
and join to the next translated point. For $t\downarrow0$
the length is at most $1-t+o(t)$, and the removed
translated interval lies within $o(t)$ of the backward
interval of length $t$, by differentiability. The hull volume error
is $o(t)$, since both hulls approach the same body with
interior and enlargement by an $o(t)$ ball is contained
in a dilation of ratio $1+o(t)$ about a common interior
point. Thus
\[
                G(-tu)\le M-3M t+o(t).
\]
Convexity along $u$ gives $G(tu)\ge M+3Mt$ for $t>0$.

For fixed $a>1$, use convexity on the line from $tz$
to $t(2au-z)$, with midpoint $atu$. This gives
\[
 G(tz)\ge 2G(atu)-G(t(2au-z))
       \ge M+3Mt(2a-|2au-z|)-O_a(t^2).
\]
Let $t\downarrow0$ and then $a\to\infty$. The coefficient
in parentheses tends to $u\cdot z$ by rationalization.
Convexity on the line through zero and $z$ now gives
$G(tz)\ge M+3Mt\,u\cdot z$ for every $t>0$.

Approximate both parts by inscribed polygonal trees
including the cut ends and all junctions, joining with
the edge $tz$. For each fixed $t$ the hulls converge
and the determinant sum is bounded by the integral
over triples of the original length elements plus
$t$ times the integral over pairs with $z$. Indeed
each chord is the integral of the unit tangent on its
interval, and the intervals are disjoint up to endpoints.
Divide by $t$ and let it tend to infinity as before.
The inequality holds for almost every tangent and hence
on the support by continuity.

\section{The size of a parallel family}
Project unit directions onto $z^\perp$ and weight their
projective angles by the projected lengths. Denote the
resulting measure by $\nu$ and its mass by $S$.
The pair integral with the factor $1/2$ becomes
$\tfrac12\iint|\sin(x-y)|\,d\nu(x)d\nu(y)$.
The absolutely convergent Fourier series
\[
        |\sin x|=\frac2\pi-\frac4\pi
          \sum_{j\ge1}\frac{\cos(2jx)}{4j^2-1}
\]
follows by integration of the coefficients. All the
subtracted integrals are nonnegative, being squared
Fourier magnitudes. This gives the upper bound $S^2/\pi$.

For an atom of mass $\alpha$ at $[z]$, Cauchy's
inequality off that atom and isotropy give
\[
         3\pi B\le S^2\le(1-\alpha)
               \int(1-(z\cdot u)^2)\,d\mu(u)
                      =2(1-\alpha)/3 .
\]
This proves Theorem~\ref{direction}.

The accompanying \texttt{Item20Strain.lean} checks
supporting second variation algebra, the leaf estimate,
directional identities and scalar slope and mass bounds.
The geometric proofs and differentiations are written
arguments.


\begin{thebibliography}{9}
\bibitem{Leaves} P. Gaur, At most four leaves for a spatial hull
volume maximizer, manuscript (2026), Paper 071.
\bibitem{V} P. Gaur, First variations of convex hull volume at the
helix with cuts and branches, manuscript (2026), Paper 064.
\bibitem{K}  Polyominoes with maximum convex hull:
a diploma thesis and beyond, \href{https://arxiv.org/abs/2612.18485}{arXiv:2612.18485} (2026).
\end{thebibliography}
\end{document}